\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz,fancyhdr}
\definecolor{ink}{RGB}{23,54,83}
\definecolor{sea}{RGB}{0,99,95}
\definecolor{rust}{RGB}{164,64,29}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sharp ordered Ramsey bounds for matchings},pdfauthor={David Ganz},pdfsubject={Typical matchings, complete interval minors and interval chromatic number},pdfkeywords={Ordered Ramsey numbers, perfect matchings, interval chromatic number, interval minors}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ci}{\chi_{<}}
\newcommand{\ro}{r_{<}}
\newcommand{\imn}{\iota}
\newcommand{\pr}{\mathbb P}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\DeclareMathOperator{\lca}{lca}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Sharp ordered Ramsey bounds\\[2pt]for matchings\par}
\medskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}
\begin{abstract}
For even $n$, the largest two-colour ordered Ramsey number of a
perfect matching on $n$ vertices is $\exp(\Theta((\log n)^2))$.
One colouring gives the lower bound simultaneously for almost every
perfect matching. This answers Problem~6.2 of Conlon, Fox, Lee and
Sudakov at the level of the order of the exponent.

We also determine, up to absolute constant factors, the logarithm
of the maximum at each prescribed interval chromatic number.
With at most $k$ independent intervals the maximum is
$n^{\Theta(\log k)}$. Requiring exactly $k$ gives a different law
near $n/2+1$.
The construction labels pairs at successive depths of a tree.
Local sparsity bounds the cliques formed by inherited labels,
and a test on $t$ vertices depends on at most $t-1$ local
conditioning events. The same method gives a sharp bound in the
exponent for monochromatic complete interval minors and improves
the multicolour lower bound for matchings by a factor of
$\log\log n$ in the exponent.
\end{abstract}

\section{Introduction}

How large a complete ordered graph must one colour to force a given
matching? For a perfect matching on $n$ vertices, without the order constraint
it suffices to inspect $n-1$ disjoint pairs, since at least $n/2$
have the same colour. Fixing the order can raise the logarithm of
the answer from order $\log n$ to order $(\log n)^2$.

Write $[n]=\{1,\ldots,n\}$ with its natural order. An ordered copy of
a graph $H$ on $[n]$ in a graph on $[N]$ is a strictly increasing
injection carrying edges to edges. There is no condition on nonedges.
For $q\ge 2$ let $\ro(H;q)$ be the least $N$ such that every
$q$-colouring of the pairs of $[N]$ contains a monochromatic ordered
copy of $H$. Write $\ro(H)=\ro(H;2)$. Logarithms are natural unless
a base is indicated. We count vertices, so a perfect matching of
order $n$ has $n/2$ edges.

\begin{main}\label{thm:main}
There are absolute constants $c,C>0$ such that for every sufficiently
large even $n$,
\[
 \exp(c(\log n)^2)
 \ \le\ \max_{M}\ro(M)\ \le\ \exp(C(\log n)^2),
\]
where $M$ ranges over perfect matchings on $[n]$.
There is a single red-blue colouring on at least $\exp(c(\log n)^2)$
vertices in which a uniform random such $M$ has no monochromatic
ordered copy with probability at least $1-\exp(-c n^{1/10})$.
The same bounds for the maximum hold at all sufficiently large
orders if isolated vertices are allowed.
\end{main}

Conlon, Fox, Lee and Sudakov \cite[Theorems 1.1, 1.2 and 2.3]{CFLS}
proved the upper bound and obtained a lower bound with exponent of
order $(\log n)^2/\log\log n$, including for a random matching.
Balko, Cibulka, Kr\'al and Kyn\v cl \cite{BCKK} independently
obtained that lower scale for arbitrarily large matchings.
Theorem~\ref{thm:main} closes the gap posed in
\cite[Problem 6.2]{CFLS}. It leaves open the leading constant
in the logarithm. In particular, the result concerns the unrestricted
problem. The much finer question for interval chromatic number two
in \cite[Problem 6.3]{CFLS} is separate.

\subsection{Two ways to prescribe the interval chromatic number}

The \emph{interval chromatic number} $\ci(H)$ is the least number of
consecutive independent sets partitioning the vertex order. For even
$n$, write $R_{\le}(n,k)$ and $R_{=}(n,k)$ for the maximum of
$\ro(M)$ over perfect matchings on $[n]$ subject to $\ci(M)\le k$
and $\ci(M)=k$, respectively.

\begin{main}\label{thm:k}
Let $n\ge2$ be even, $2\le k\le n/2+1$ and $h=n-2(k-1)$. Uniformly in this range,
\begin{align}
 \log R_{\le}(n,k)&=\Theta\big(\log n\cdot\log k\big),
       \label{eq:atmost}\\
 \log R_{=}(n,k)&=\Theta\big(\log n+
      \log(h+2)\cdot\log\min\{k,h+2\}\big).
        \label{eq:exact}
\end{align}
All constants are absolute.
\end{main}

To see the distinction, take $k=n/2+1$. Each edge requires a cut
between its ends. In the only perfect matching requiring $n/2$
cuts, every edge joins consecutive vertices. This matching has
linear Ramsey number, as also noted in \cite[Section 2]{CFLS}.
Yet the family with \emph{at most} this many intervals contains
all perfect matchings. The parameter $h$ counts the vertices left
after removing a largest family of edges with disjoint spans.
We show that at most $3h$ vertices are needed to account for
the growth beyond a polynomial factor.

The upper bound in \eqref{eq:atmost} follows from the multipartite
induction of Conlon, Fox, Lee and Sudakov \cite[Theorem 2.1]{CFLS}.
The lower bound requires control even when $k$ grows arbitrarily
slowly with $n$. In particular it determines the order, as a
function of $k$, of the exponent for forests asked about by
Gishboliner and Li \cite[Question 1.2]{GL}. We give the deduction
and an elementary proof of the needed forest upper bound in
Section~\ref{sec:forest}. This does not determine the optimal
exponent for each fixed $k$. At $k=2$, for example,
Balko, Jel\'inek and Valtr \cite[Theorem 3.5]{BJV} obtain a lower
bound of order $n^2/(\log n)^2$ in the random permutation matching
model, which fixes two independent intervals.

\subsection{Complete interval minors and more colours}

A \emph{complete interval minor of order $s$} in an ordered graph $G$
consists of pairwise disjoint nonempty intervals $I_1<\cdots<I_s$
such that each two have an edge between them. The intervals can be
enlarged to partition the order. Let $\imn(G)$ be the greatest such
$s$. Minimizing over two-colourings of $[N]$ with spanning colour
graphs $G_{\rm red},G_{\rm blue}$, put
\[
 D(N)=\min_{G_{\rm red},G_{\rm blue}}\,
       \max\{\imn(G_{\rm red}),\imn(G_{\rm blue})\}.
\]

\begin{main}\label{thm:minor}
As $N\to\infty$, $\log D(N)=\Theta(\sqrt{\log N})$.
\end{main}

Bourneuf, Cocquet, Tang and Thomass\'e
\cite[Section 4.2, Lemma 22]{BCTT} proved the lower bound and
sketched a construction giving $\log D(N)=O(\sqrt{\log N\log\log N})$.
The new direction is the construction with $\log D(N)=O(\sqrt{\log N})$.
Li \cite[Section 2]{Li} used complete interval minors to give
a common obstruction to almost all matchings for any fixed number
of colours. We use that reduction and improve the initial step
of his construction.

\begin{main}\label{thm:q}
Fix an integer $q\ge2$. For all sufficiently large even $n$
there is a $q$-colouring on at least
\[
 \exp\left(c_q\frac{(\log n)^q}{(\log\log n)^{q-2}}\right)
\]
vertices avoiding a monochromatic ordered copy of a proportion at least
$1-\exp(-c_q n^{1/10})$ of all perfect matchings on $[n]$, for some
$c_q>0$.
\end{main}

The denominator in Li's lower bound
\cite[Theorem 1.2]{Li} is $(\log\log n)^{q-1}$. The upper bound
has logarithm $O_q((\log n)^q)$, also a consequence of
Balko and Grinerov\'a \cite[Theorem 2]{BG}. For $q>2$ our estimates
still differ by a factor of order $(\log\log n)^{q-2}$ in the
exponent.

\subsection{How the construction works}

In an ordered substitution, each vertex is replaced by an interval.
A clique of size $a$ in the outer graph allows $a$ copies of an inner
complete interval minor to be joined. Thus even a logarithmic clique
can be expensive when a substitution is repeated many times.
We instead leave most pairs undecided at each depth. The labels
already assigned to a pair of nodes constrain every pair of their
descendants. We want each large set to see every label while keeping
enough pairs undecided for the next depth.

Two observations resolve this tension. First, if a large clique of
decided pairs appears, some subtree distributes its vertices thinly
at every depth below its root. A bound on freshly decided pairs in
small sets then rules out the clique by counting the first depth
at which each pair was decided. Second, we enforce this bound
separately for each lowest common ancestor. A test set of $t$
vertices has at most $t-1$ branching ancestors, regardless of the
size of the tree. This makes the cost of conditioning small enough
to test even partitions of the set. Those partitions will let us
prescribe the interval chromatic number.

The distinction between a label and a colour matters for the
multicolour problem. A label rules out one colour on all descendant
pairs. For two colours this fixes the other colour. For more colours
it leaves a list of possibilities. We first control interval minors
in every graph of allowed pairs, and only then reduce the lists to
single colours.

\clearpage
\section{A tree of partial labellings}\label{sec:tree}

Fix $B=128$. Let $t$ be a large integer and let
\begin{equation}\label{eq:scale}
 1\le L\le \frac{\log t}{4\log B},\qquad A=B^L,\qquad p=t^{-1/2}.
\end{equation}
Use the complete rooted $t$-ary tree of height $L$. At depth $j$
the nodes are the words in $[t]^j$ in lexicographic order, starting
with the empty word at depth zero. The leaves below any node form
an interval. Ancestors and descendants may include the node itself
unless stated otherwise.

At each depth we partially label the unordered pairs of distinct
nodes with elements of $[q]$. A label $a$ \emph{excludes} colour $a$.
If a pair receives a label, every pair between the two descendant
sets at any later common depth inherits that label. A pair receiving
a label for the first time is called \emph{fresh}. We only assign
fresh labels to unlabelled pairs. Thus each labelled pair has a unique
first labelled ancestor pair.

We impose two conditions at each depth $j$.
\begin{description}
\item[Local sparsity.] For a node $v$ at depth $j-i$ with
$1\le i\le j$, let $E_i(v)$ be the fresh pairs at depth $j$
whose lowest common ancestor is $v$. For any set $W$ of at most
$2B^i$ descendants of $v$ at depth $j$,
\begin{equation}\label{eq:sparse}
 \big|E_i(v)\cap\tbinom{W}{2}\big|\le 8i|W|.
\end{equation}
\item[Partition test.] For every set $T$ of $t$ nodes at depth
$j$ and every partition of $T$ into classes of size at most
$t/(8A)$, each label in $[q]$ occurs on a pair joining distinct
classes. Inherited and fresh labels both count.
\end{description}

\begin{proposition}\label{prop:tree}
Fix $q\ge2$. For all sufficiently large $t$ and each height in
\eqref{eq:scale}, there is a partial labelling satisfying both conditions at all depths.
\end{proposition}

\subsection{A weighted estimate}

We use the local edge bound even when the nodes are sampled from a
nonuniform distribution.

\begin{lemma}\label{lem:weight}
Let $m$ be a positive integer and $G$ a finite graph in which every
set $W$ of size at most $2m$ spans at most $a|W|$ edges. If $\mu$
is a probability distribution on the vertices with every atom at
most $1/m$, then two independent samples are adjacent with probability
at most $4a/m$.
\end{lemma}

\begin{proof}
Let $P$ be the adjacency matrix and put $z=m\mu$. Its coordinates
are in $[0,1]$ and sum to $m$. For every vector $b$, the sum of
the $m$ largest coordinates of $b$ is at least $z^\mathsf{T}b$.
Indeed, any mass outside those coordinates can be moved onto them
without exceeding capacity one or decreasing the sum.
Apply this first to $b=Pz$, then to $b=P^\mathsf{T}\mathbf 1_X$,
where $X$ comprises the $m$ indices chosen in the first step. For
some $m$-set $Y$ we have
\[
 z^\mathsf{T}Pz
 \le \mathbf 1_X^\mathsf{T}Pz
 \le \mathbf 1_X^\mathsf{T}P\mathbf 1_Y
 \le 2e_G(X\cup Y)\le 4am.
\]
The penultimate inequality allows $X$ and $Y$ to overlap.
Division by $m^2$ proves the assertion.
\end{proof}

\subsection{Cliques of labelled pairs}

\begin{lemma}\label{lem:clique}
Assume local sparsity through depth $j$. The graph of labelled pairs there has clique number at most $B^j$.
This also holds just after inheritance if earlier depths satisfy local
sparsity.
\end{lemma}

\begin{proof}
Before fresh choices the sets of fresh pairs at depth $j$ are empty,
so the second assertion follows from the first. Suppose a clique $S$
has more than $B^j$ nodes. For a node $x$ at depth $d(x)\le j$
let $s_x$ count the members of $S$ below $x$. Choose $v$ maximizing
\[
 \frac{s_v}{B^{j-d(v)}}.
\]
At the root the ratio exceeds one, whereas at depth $j$ it is at
most one. Hence $h=j-d(v)>0$. Choose a uniform member of $S$ below
$v$. Its ancestor $i$ levels below $v$ has distribution
\[
 \mu_i(x)=s_x/s_v\le B^{-i},\qquad 1\le i\le h,
\]
by the maximizing property. This holds at every level.

Take two independent such members, allowing repetition. Their first
children below $v$ differ with probability
$1-\sum_x\mu_1(x)^2\ge1-1/B$. Whenever they differ, the two
members are distinct, so their pair is labelled. Its earliest label
must be on a pair with lowest common ancestor $v$, at some distance
$i$ between $1$ and $h$. By Lemma~\ref{lem:weight} applied to
$E_i(v)$ with $m=B^i$ and $a=8i$, the probability that their
ancestors form such a fresh pair is at most $32i/B^i$. Therefore
\[
 1-\frac1B\le \sum_{i=1}^h\frac{32i}{B^i}
 \le \frac{32B}{(B-1)^2}<1-\frac1B
\]
for $B=128$, a contradiction.
\end{proof}

\subsection{Independent choices grouped by ancestor}

\begin{proof}[Proof of Proposition~\ref{prop:tree}]
Proceed in order of depth. At the root both requirements are
vacuous. Fix any successful history through depth $j-1$ and carry
out the inheritance at depth $j$. All probabilities in this step
refer to this fixed history.

\smallskip\noindent
\emph{Undecided pairs across a partition.}
By Lemma~\ref{lem:clique} the graph of inherited pairs has clique
number at most $B^j\le A$. On any $t$-set $T$ there are at least
$t^2/(2A)-t/2$ undecided pairs. Indeed, in the graph of undecided
pairs a random permutation selects an independent set by taking
every vertex earlier than all its neighbours. If this graph has $e$
edges, the expected size is
\[
 \sum_{x\in T}\frac{1}{1+\deg(x)}
 \ge \frac{t^2}{t+2e}.
\]
The selected set is a clique of inherited pairs, which gives the
claim. In a permitted partition each vertex has at most $t/(8A)$
classmates. Hence at most $t^2/(16A)$ pairs are internal to
classes. For large $t$ the number of undecided cross-pairs is at least
\begin{equation}\label{eq:free}
 \frac{7t^2}{16A}-\frac t2\ \ge\ \frac{t^2}{3A}
 \ \ge\ \frac{t^{7/4}}3\qquad (A\le t^{1/4}).
\end{equation}

\smallskip\noindent
\emph{Local success.}
Independently for each undecided pair, choose one uniform label
with probability $p$ and leave the pair undecided otherwise.
Each specific label thus has probability $p/q$. Group the variables by the lowest common ancestor of the
pair. For each such ancestor $v$ at distance $i$ above depth $j$,
let $S_v$ denote success of all the tests \eqref{eq:sparse} for
this $v$ at the current depth. These events depend on disjoint
groups of variables.

For each $1\le w\le 2B^i$ there are at most $t^{iw}$ sets of
$w$ descendants to consider. Failure on one set requires at least
$8iw$ fresh pairs in that group. Its probability is at most
\[
 \binom{\binom w2}{8iw}p^{8iw}
 \le \left(\frac{\mathrm e wp}{16i}\right)^{8iw}
 \le t^{-2iw}.
\]
Here impossible choices count as zero. The middle estimate follows
from $\binom ab\le(\mathrm e a/b)^b$, obtained by taking the
$b$th term in $(1+b/a)^a\le\mathrm e^b$ for $1\le b\le a$.
The last estimate uses $w\le2t^{1/4}$. Thus
\begin{equation}\label{eq:group}
 \pr(S_v^c)\le\sum_{w\ge1}t^{-iw}\le 1/(t-1)<1/2.
\end{equation}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=0.78cm,
 every node/.style={font=\small}, branch/.style={circle,fill=sea,inner sep=2.5pt},
 single/.style={circle,draw=ink,fill=white,inner sep=1.8pt}]
\coordinate (r) at (0,3);
\coordinate (a) at (-2.6,2);
\coordinate (b) at (2.6,2);
\foreach \i/\x in {1/-3.7,2/-1.5,3/1.5,4/3.7} {\coordinate (p\i) at (\x,1);}
\draw[ink,thick] (p1)--(a)--(r)--(b)--(p4) (a)--(p2) (b)--(p3);
\foreach \i/\x/\j in {1/-4.4/1,2/-3/1,3/-1.5/2,4/1.5/3,5/3/4,6/4.4/4}{
 \draw[ink,thick] (p\j)--(\x,0) node[circle,fill=ink,inner sep=2pt]{} node[below=4pt] {$x_{\i}$};}
\foreach \v in {r,a,b,p1,p4} \node[branch] at (\v) {};
\foreach \v in {p2,p3} \node[single] at (\v) {};
\node[above right,sea] at (r) {$\lca(x_2,x_5)$};
\node[left=3pt,sea] at (a) {$\lca(x_1,x_3)$};
\end{tikzpicture}
\caption{The paths from six test nodes to the root. Only the five
filled internal nodes can index groups affecting the test. The open
nodes can have many children outside these paths.}
\label{fig:branch}
\end{figure}

\smallskip\noindent
\emph{Cost of conditioning.}
Condition on $S=\bigcap_v S_v$, which has positive probability by
independence and \eqref{eq:group}. Fix one partition test and let
$F$ be the event that a specified label is missing across its classes.
Let $J$ consist of groups containing undecided cross-pairs of this
test. Every $v\in J$ branches in the union of the paths from $T$
to the root. This tree has $t$ leaves. The sum of the numbers of
children minus one over its internal nodes is $t-1$, by counting
edges. Thus $|J|\le t-1$ (Figure~\ref{fig:branch}).

The event $F$ is determined by variables in these groups alone.
Cancelling the factors from all other groups gives
\[
 \pr(F\mid S)
 =\frac{\pr(F\cap\bigcap_{v\in J}S_v)}
         {\prod_{v\in J}\pr(S_v)}
 \le 2^{t-1}\pr(F)
 \le 2^{t-1}\exp\left(-\frac{t^{5/4}}{3q}\right).
\]
The last inequality uses \eqref{eq:free} before conditioning.
It also holds if inheritance already supplies the specified label.
No independence of individual pairs after conditioning is needed.

There are at most $(t^j)^t$ choices of $T$ and at most $t^t$
partitions of each, by encoding a partition by a map to $[t]$.
The conditional probability of any failure is at most
\[
 q(t^j)^t t^t 2^{t-1}\exp\left(-\frac{t^{5/4}}{3q}\right)<1.
\]
Indeed the positive terms in the logarithm are $O_q(t(\log t)^2)$
uniformly in $j\le L$. Choose one successful outcome at this depth
and continue. This finite induction proves the proposition.
\end{proof}

Finally, on the leaves assign an arbitrary excluded label to every
pair still undecided. We apply no sparsity condition after completion.
For $a\in[q]$, write $G_a$ for the graph of pairs on which $a$
is allowed, meaning that the excluded label differs from $a$.
Every pair belongs to exactly $q-1$ graphs. For $q=2$ these graphs
give an ordinary two-colouring.

\section{Complete interval minors and typical matchings}\label{sec:minor}

For a nonempty leaf interval $I$, let $v(I)$ be the deepest node
whose descendant leaves contain $I$. Equivalently, it is the lowest
common ancestor of the two extreme leaves, with a singleton assigned
to its own leaf.

\begin{lemma}\label{lem:capacity}
In a family of disjoint nonempty leaf intervals, at most $t-1$
intervals are assigned to any one node. Moreover,
\[
 \imn(G_a)\le (L+1)(t-1)^2 \qquad (a\in[q]).
\]
\end{lemma}

\begin{proof}
At a leaf the capacity is one. An interval assigned to an internal
node meets at least two of its child blocks and crosses a boundary
between consecutive children. Crossing a boundary requires containing
the two leaves flanking it. Disjoint intervals cannot cross the same
boundary, and there are $t-1$ boundaries.

Now take a complete interval minor of $G_a$. At any depth there are
at most $t-1$ distinct assigned nodes. Otherwise choose $t$ of them
and use the partition test with singleton classes, which are allowed
since $t/(8A)\ge1$. A pair has excluded label $a$, so no edge of
$G_a$ joins the two corresponding descendant sets. This contradicts
the definition of the minor. Sum the capacity over all depths.
\end{proof}

\begin{lemma}\label{lem:height}
Taking $L=\floor{\log t/(4\log B)}$ gives, for all large $t$,
\[
 \frac{(\log t)^2}{8\log B}\le\log(t^L)
 \le\frac{(\log t)^2}{4\log B}.
\]
\end{lemma}
\begin{proof}
The quantity inside the floor is at least two, so rounding down
retains at least half its value.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:minor}]
Use $q=2$ and
$t=\ceil{\exp(\sqrt{8\log B\log N})}$ with the height of
Lemma~\ref{lem:height}. There are at least $N$ leaves. Restrict
to the first $N$, whose intervals are also intervals of the whole
order. Lemma~\ref{lem:capacity} gives the desired upper bound since
$\log((L+1)t^2)=O(\sqrt{\log N})$.

For the other direction we give the splitting argument of
\cite[Lemma 22]{BCTT}. For any integer $s\ge2$, a colouring on
$s^j$ vertices contains a red complete interval minor of order $s$
or a blue clique of order $2^j$. This holds for $j=0$. For $j\ge1$
split into $s$ consecutive equal parts. If some two have no red edge
between them, apply the induction to both of those parts. In the
absence of a red minor their blue cliques join. Otherwise the parts
themselves give the red minor. Set $s=2^j$ and
$j=\floor{\sqrt{\log_2 N}}$. Since $2^{j^2}\le N$ and a blue
clique gives a minor using singletons, this yields the lower bound.
\end{proof}

\subsection{One colouring for a family of matchings}

If $H$ embeds in $G$ in order, then $\imn(H)\le\imn(G)$. Indeed, take the interval hull of the image of each witness
interval. The hulls remain disjoint and in order, and all witness
edges persist. This is the transfer used by Li \cite[Section 2]{Li}.

For an explicit example, take $s$ consecutive blocks of $s-1$
vertices. Index the vertices in block $i$ by $[s]\setminus\{i\}$
in increasing order. Join vertex $j$ in block $i$ to vertex $i$
in block $j$ for $i<j$. The resulting perfect matching has a
complete interval minor of order $s$. One can take
$s=\floor{\sqrt n}$ and append consecutive pairs to reach even
order $n$.

We give a quantitative version for random matchings using the
exposure argument of \cite[Lemma 2.2]{CFLS}. That lemma controls
all sufficiently long disjoint intervals. A fixed partition suffices
here.

\begin{lemma}\label{lem:typical}
Let $M$ be a uniform perfect matching on $[n]$, with $n$ even.
Partition $[n]$ into $s$ consecutive blocks, each of size at least
$b\ge1$. Then
\[
 \pr\big(\imn(M)<s\big)\le \binom{s}{2}
                  \exp\left(-\frac{b^2}{2n}\right).
\]
In particular, for $s=\floor{n^{9/20}}$ the right side is at most
$\exp(-c_0 n^{1/10})$ for some absolute $c_0>0$ and all large $n$
when block sizes differ by at most one.
\end{lemma}

\begin{proof}
Fix two blocks $U,V$. Repeatedly take the first unmatched vertex
in $U$ and reveal its partner. At most two vertices of $U$ disappear
per step, so the first $\ceil{b/2}$ steps are available. Given
any preceding history, the remaining matching is uniform because
each completion was equally likely originally. If $V$ has been
missed, all its vertices remain available. The conditional chance
to hit it is thus at least $b/n$. The chance of missing it
throughout is at most $(1-b/n)^{\ceil{b/2}}$. A union bound proves
the first claim. In the balanced partition $b=\floor{n/s}\ge
n^{11/20}/2$ for large $n$, so $b^2/(2n)\ge n^{1/10}/8$,
which absorbs the logarithm of the prefactor.
\end{proof}

The choice $9/20$ is inessential. For any fixed $0<\eta<1$,
one can take $s=\lfloor n^{\eta/4}\rfloor$ and
$t=\lfloor n^{\eta/10}\rfloor$. With the height in
Lemma~\ref{lem:height}, the minor bound $(L+1)t^2$ is then
$o(s)$. The balanced blocks have size at least $n^{1-\eta/4}/2$
for large $n$, so the exceptional probability is at most
$\exp(-n^{1-\eta})$. The logarithm of the host order is still
$\Omega_\eta((\log n)^2)$.

\clearpage
\subsection{The upper bound for matchings}

An ordered complete multipartite graph has consecutive parts and
all edges between distinct parts. We do not prescribe edges inside
the parts in a monochromatic copy.

\begin{lemma}[Conlon, Fox, Lee and Sudakov {\cite[Theorem 2.1]{CFLS}}]
\label{lem:upper}
For an ordered matching $M$ on $n\ge2$ vertices, possibly with
isolated vertices,
\[
 \ro(M)\le n^{1+\ceil{\log_2\ci(M)}}.
\]
Also $\ro(M)\le n^{\ceil{\log_2 n}}$.
\end{lemma}

\begin{proof}
For $j\ge0$ and $b\ge1$, every colouring on $bn^j$ vertices
contains a red $M$ or a blue ordered complete $2^j$-partite graph
with $b$ vertices per part. For $j=0$ the latter has no required
edges. Otherwise split the order into $n$ consecutive equal parts,
one for each vertex of $M$. If every edge of $M$ has a red edge
between the corresponding parts, select one per edge. Because the
edges form a matching, no part is used twice. Choose arbitrary
representatives for isolated vertices. This gives a red copy.
If an edge fails the test, the two corresponding parts are completely
blue to one another. Apply induction in both parts. Unless one
contains a red copy, the two blue multipartite graphs join in order.

Take $b=n$ and $j=\ceil{\log_2\ci(M)}$. The blue parts accommodate
the independent intervals of $M$. Taking $b=1$ and
$j=\ceil{\log_2 n}$ instead gives a blue clique of size at least $n$
in the absence of a red copy.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use $q=2$, $t=\floor{n^{1/5}}$ and the height of
Lemma~\ref{lem:height}. The colouring has $\exp(\Omega((\log n)^2))$
vertices. Both colour classes have complete interval minor number
at most
\[
 (L+1)t^2=O(n^{2/5}\log n)<\floor{n^{9/20}}
\]
for large $n$. By Lemma~\ref{lem:typical} this single colouring
excludes the stated proportion of perfect matchings. It also excludes
the explicit matching above. For odd $n$ use the construction for
$n-1$ and append an isolated vertex to the matching. The upper
bound is Lemma~\ref{lem:upper}.
\end{proof}

\section{Prescribing the interval chromatic number}\label{sec:prescribe}

The previous obstruction uses an edge between every two blocks.
To keep an independent interval intact we must allow missing edges
between blocks of the same interval. We arrange the blocks in
consecutive groups, called rows. The partition test will be applied
to nodes grouped by their row of origin.

\begin{lemma}\label{lem:rows}
For some absolute $r_0$, let $r_0\le r\le t$,
$L=\lfloor(\log r)/(4\log B)\rfloor$ and $m=t^3$.
For large $t$ the two-colouring of Proposition~\ref{prop:tree}
excludes a monochromatic ordered copy of any graph on $r$ consecutive
rows of $m$ consecutive nonempty blocks each, with an edge between
every two blocks in distinct rows.
\end{lemma}

\begin{proof}
Choose $r_0$ large enough that $L\ge1$ and
$r/(L+1)\ge16B^L$ for $r\ge r_0$. This is possible since
$B^L\le r^{1/4}$. Suppose a copy exists in colour $a$. Take the
interval hulls of the block images. They are pairwise disjoint.
Assign each hull to its deepest containing node as in
Lemma~\ref{lem:capacity}.

For each row, some depth accounts for at least $m/(L+1)$ of its
hulls. By the node capacity in Lemma~\ref{lem:capacity} this gives
at least $m/((L+1)(t-1))$ distinct assigned nodes at that depth.
Choose one such depth per row. At least $r/(L+1)$ rows choose
the same depth $j$. In each of these rows discard the first and last
of its distinct assigned nodes at depth $j$. At least $t$ remain
for each row, since $t^3/((L+1)(t-1))-2\ge t$ for large $t$.

Each retained node has its entire leaf interval inside the hull
of its row. Indeed there are hulls from this row in nodes strictly
before and strictly after it at the same depth. Thus the retained
nodes of different rows are distinct, even if the embedding skips
arbitrarily many leaves between rows.

Choose $16A$ such rows, where $A=B^L$. Select a total of $t$
retained nodes as evenly as possible from them. The partition of
these nodes by rows has maximum class size
\[
 \ceil{\frac{t}{16A}}\le \frac{t}{8A},
\]
using $A\le t^{1/4}$ and $t$ sufficiently large. By the partition
test, some two selected nodes in different rows have excluded label
$a$. Choose a witness block assigned to each. Their required edge
cannot have colour $a$, a contradiction.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.78cm,y=.75cm,every node/.style={font=\small}]
\foreach \i/\c in {0/sea,1/rust,2/ink}{
 \pgfmathtruncatemacro{\num}{\i+1}
 \fill[\c!8] (5.25*\i-.18,-.42) rectangle (5.25*\i+4.18,.42);
 \node[\c] at (5.25*\i+2,-.83) {row $\num$};
 \foreach \j in {0,...,3}{
  \draw[\c,thick] (5.25*\i+\j+.04,-.25) rectangle (5.25*\i+\j+.96,.25);
 }
}
\foreach \a/\b in {1.15/5.75,1.25/6.75,1.35/7.75,1.45/8.75,1.55/11,1.65/12,1.75/13,1.85/14}{
 \draw[sea!85!black,thin] (\a,.08) to[out=75,in=110] (\b,.08);
 \fill[sea] (\a,.08) circle (1.25pt);
 \fill[ink] (\b,.08) circle (1.25pt);
}
\end{tikzpicture}
\caption{Three rows and four blocks per row. Only the edges from
the second block of the first row are shown. Each uses a different
endpoint there. No edges are needed within a row.}
\label{fig:rows}
\end{figure}

\begin{proof}[Proof of \eqref{eq:atmost}]
Lemma~\ref{lem:upper} gives the upper bound. For the lower bound
let $t=\floor{n^{1/8}}$ and $r=\min\{k,t\}$. First assume $r\ge r_0$
and $n$ sufficiently large. Use $m=t^3$. In each of $r$ rows put
$m$ blocks, and in each block put one vertex for each block in a
different row. For each unordered pair of blocks in distinct rows,
join their two mutually assigned vertices (Figure~\ref{fig:rows}).
The resulting perfect matching uses $r(r-1)m^2\le t^8\le n$
vertices. Complete it to order $n$ by inserting one endpoint of
each extra edge into the first row and the other into the second.
The $r$ rows remain independent and the original matching remains
an ordered subgraph.

By Lemma~\ref{lem:rows}, the Ramsey number exceeds $t^L$.
Increasing $r_0$ if needed gives $L\ge\log r/(8\log B)$.
For large $n$, $\log t\ge(\log n)/9$ and
$\log r\ge(\log k)/9$ since $k\le n$. This proves the asserted
lower bound. If $r<r_0$ and $n$ is large, $k$ is bounded and the
trivial lower bound $n$ suffices. A perfect matching between two
consecutive halves exists for every even $n$, so decreasing the
absolute constant covers the remaining finite cases.
\end{proof}

\subsection{A small matching after removing consecutive pairs}

For an edge with endpoints $i<j$, call
$\{i,i+1,\ldots,j-1\}$ its \emph{cut interval}. A cut indexed by
$x$ separates $x$ and $x+1$. A partition into independent intervals
is equivalent to a choice of cuts meeting every cut interval.

\begin{lemma}\label{lem:reduce}
If a perfect matching $M$ on $[n]$ has $\ci(M)=k$, then it has
$k-1$ edges with pairwise disjoint cut intervals and no larger such
family. Deleting some edges joining consecutive vertices, together
with their endpoints, leaves an ordered perfect matching $H$ on at
most $3h$ vertices, where $h=n-2(k-1)$. It may be empty.
\end{lemma}

\begin{proof}
Choose a remaining cut interval with smallest right endpoint, take
that endpoint as a cut, and discard every interval it hits. Repeat
until none remain. At each step every surviving interval begins
strictly to the right of the chosen cut. The chosen intervals are
pairwise disjoint and the same number of cuts suffice to hit all
intervals. Every hitting set must meet each chosen interval, proving
both optimality assertions.

The $k-1$ chosen edges have disjoint closed vertex spans as well,
since no two matching edges share an endpoint. Keep the $h$ vertices
off these edges. They form a matching among themselves. Also keep
each chosen edge whose span contains any of these $h$ vertices.
At most $h$ chosen edges are kept. Every other chosen edge has
no vertex between its ends, because disjointness also excludes
endpoints of the other chosen edges. Removing those consecutive
pairs gives the required $H$.
\end{proof}

\begin{lemma}\label{lem:insert}
Suppose an ordered matching $M$ on $n\ge2$ vertices is reduced to
$H$ by deleting edges that join consecutive vertices in the original
order, together with their endpoints. With $u=\ro(H)$ for nonempty
$H$ and $u=0$ otherwise,
\[
 \ro(M)\le u+(u+1)n^2 .
\]
\end{lemma}

\begin{proof}
Reserve $u$ test vertices separated and flanked by $u+1$ gaps of
$n^2$ vertices each. If there is a monochromatic clique of order
$n$ we are done. Otherwise partition each gap into $n$ consecutive
blocks of $n$ vertices each. Every block contains an edge of each
colour.

Find a monochromatic $H$ on the test vertices, choosing either
colour if $H$ is empty. Each run of deleted pairs belongs before,
between or after the selected images of the vertices of $H$.
There is a full reserved gap in each required position, and distinct
positions can use distinct gaps. In that gap use one block per
deleted pair, in order, taking an edge of the chosen colour.
All the deleted pairs were consecutive in the original order,
so these choices restore exactly the required vertex order.
\end{proof}

\begin{proof}[Proof of \eqref{eq:exact}]
For the upper bound take $H$ from Lemma~\ref{lem:reduce}. Its
interval chromatic number, when nonempty, is at most $k$ by
restriction and at most $3h$ by its order. Lemma~\ref{lem:upper}
gives
\[
 \log(1+u)=O\big(\log(h+2)\log\min\{k,h+2\}\big).
\]
Indeed $3h\le3(h+2)$ and
$\min\{k,3h\}\le3\min\{k,h+2\}$. The empty case is immediate.
Lemma~\ref{lem:insert} adds only $O(\log n)$ to this estimate.

For the lower bound first suppose $h\ge2$. It is even. Choose an
$h$-vertex perfect matching $P$ attaining
$R_{\le}(h,\min\{k,h/2+1\})$ and put $k_0=\ci(P)\le k$.
Append $k-k_0$ consecutive disjoint pairs to the right. Each pair
increases the interval chromatic number by exactly one, since its
unique required cut is new and no extra cut is needed between
the old and new vertices. The resulting matching has interval
chromatic number $k$.

To reach order $n$, add $k_0-1$ more edges. Fix an optimal partition
of the current order into $k$ independent intervals. Put one
endpoint of each new edge in its first part and the other in its
second part, preserving the old order. The same partition still
works, and the old matching as an ordered subgraph certifies that
fewer parts cannot suffice. The order now equals
$h+2(k-k_0)+2(k_0-1)=n$. By monotonicity and \eqref{eq:atmost},
the logarithm of its Ramsey number is at least a constant times
\[
 \log h\cdot\log\min\{k,h/2+1\}
 =\Theta\big(\log(h+2)\log\min\{k,h+2\}\big).
\]
The bound $\ro(M)\ge n$ gives the other term, and the larger of
two nonnegative terms is at least half their sum. For $h=0$ take
$n/2$ consecutive pairs and use the same trivial lower bound.
This also shows that every stated value of $k$ is attained.
\end{proof}

At $h=0$ Lemma~\ref{lem:reduce} forces precisely the consecutive
pairs. Among $n-1$ consecutive disjoint test pairs at least $n/2$
have a common colour, giving the linear upper bound $2n-2$ in
this special case.

\section{The exponent for ordered forests}\label{sec:forest}

For a fixed $k\ge2$ let $c(k)$ be the limit superior as $n\to\infty$
of $\log\ro(F)/\log n$ maximized at each $n$ over ordered forests on
$n$ vertices with $\ci(F)\le k$. This is the smallest exponent
with an $o(1)$ allowance in \cite[Question 1.2]{GL}.

\begin{corollary}\label{cor:forest}
There is an absolute $a>0$ such that
\[
 a\log k\le c(k)\le 1+\ceil{\log_2 k}.
\]
In particular $c(k)=\Theta(\log k)$ as $k$ tends to infinity.
\end{corollary}

\begin{proof}
The lower bound follows from \eqref{eq:atmost} along the even
orders. The upper bound follows from the stronger off-diagonal
theorem of Gishboliner and Li \cite[Theorem 1.1]{GL}. Here is a
self-contained argument sufficient for the exponent.

Let $F$ have $n$ vertices. We first show that on $2nb$ ordered
vertices there is a red $F$ or two separated sets of $b$ vertices
each with only blue edges between them. Separated means that
one set entirely precedes the other. Root each tree of $F$ and
write $d_x$ for the number of children of vertex $x$. Allocate to
$x$ a consecutive block of $(d_x+1)b$ vertices, putting the blocks
in the given order of $F$. This uses at most $2nb$ vertices.

Suppose the blue alternative fails. Process vertices from leaves
toward roots. Keep at least $b$ candidates in each block that can
serve as the root of a red copy of its descendant tree, using the
assigned blocks. This is immediate at leaves. For each child $y$
of $x$, fewer than $b$ vertices in the block of $x$ lack a red
neighbour among the candidates for $y$, since the blocks are
separated. Discarding these vertices for all children leaves at
least $b$. Any survivor works, as the child subtrees occupy
disjoint sets of blocks. Combining the components gives a red $F$.

Now on $n(2n)^j$ vertices we get a red $F$ or a blue ordered complete
$2^j$-partite graph with $n$ vertices per part. For $j=0$ there
is nothing to check. Otherwise use the preceding argument with
$b=n(2n)^{j-1}$ and recurse in both separated sets. In the absence
of a red $F$ the two blue graphs join. Take $j=\ceil{\log_2 k}$
and embed $F$ using its independent intervals. For fixed $k$ the
factor $2^j$ in $n(2n)^j$ does not affect the limiting exponent.
\end{proof}

\section{More than two colours}\label{sec:many}

We include the amplification argument of Li
\cite[Definition 2.4 and Lemmas 2.3, 2.6 and 2.7]{Li}.
A \emph{$b$-cover} on $N$ vertices is a list of $q$ ordered
graphs on $[N]$ such that each pair belongs to exactly $b$ graphs.
The graphs $G_a$ of Section~\ref{sec:tree} form a $(q-1)$-cover.
Our gain comes from obtaining this cover on $t^L$ vertices before
using any of the following reductions.

For ordered graphs $G,H$, the substitution $G[H]$ replaces each
vertex of $G$ by a consecutive copy of $H$, joining two distinct
copies completely if their indices are adjacent in $G$ and leaving
them anticomplete otherwise. Denote the $d$-fold substitution power
by $G^{[d]}$, with $G^{[1]}=G$.

\begin{lemma}[Li {\cite[Lemma 2.3]{Li}}]\label{lem:sub}
For nonempty $G,H$,
\[
 \imn(G[H])\le 2\imn(G)+\omega(G)\imn(H).
\]
Consequently $\imn(G^{[d]})\le(\omega(G)+2)^{d-1}\imn(G)$ for $d\ge1$.
\end{lemma}

\begin{proof}
Take a complete interval minor. Intervals lying inside individual
copies of $H$ use a clique of copy indices in $G$. At most $\imn(H)$
such intervals occur in any one copy. Each remaining interval meets
at least two copies. List these crossing intervals in order and
project each to the interval of copy indices that it meets. The
rightmost index of each projection is at most the leftmost index
of the next, and each projection has distinct ends. Consequently
taking alternate projections gives disjoint intervals. In either parity
class the witnessing edges must run between distinct copies and
therefore project to edges of $G$. Each class has at most $\imn(G)$
members. This proves the inequality. Iterate with
$H=G^{[d-1]}$, using $\imn(H)\ge\imn(G)$, to obtain the power bound.
\end{proof}

\begin{lemma}[Li's cover reduction]\label{lem:cover}
Fix $q$. For all sufficiently large $N$, given a $b$-cover
$(H_a)_{a\in[q]}$ on $N$ vertices with $2\le b\le q$ and
an integer $d\ge1$, there exists a $(b-1)$-cover
$(H'_a)_{a\in[q]}$ on $N^d$ vertices satisfying
\[
 \imn(H'_a)\le (8q\log N)^d\imn(H_a)\qquad (a\in[q]).
\]
\end{lemma}

\begin{proof}
Independently on each pair delete one uniformly chosen allowed
colour. For a fixed $a$, a given $u$-set can remain a clique of
colour $a$ only if it was one originally, and then its survival
probability is $(1-1/b)^{\binom u2}$. With $u=\ceil{4q\log N}$,
the chance of such a clique in any remaining graph is at most
\[
 qN^u\exp\left(-\frac{u(u-1)}{2q}\right)<1
\]
for all sufficiently large $N$. Fix an outcome with all clique
numbers below $u$. Deletion cannot increase $\imn$.

Take the $d$-fold substitution power of every resulting graph,
using the same lexicographic order on $[N]^d$. Each pair of distinct
words receives exactly the colours allowed on the entries at its
first differing coordinate. Thus the multiplicity remains $b-1$.
Lemma~\ref{lem:sub} gives the claimed bound since
$u+2\le8q\log N$ for large $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:q}]
Put $x=\log n$, $t=\floor{n^{1/10}}$, and use the height of
Lemma~\ref{lem:height}. Start from the $(q-1)$-cover on $N_0=t^L$
vertices. Its largest complete interval minor in a single colour
has order at most $(L+1)t^2\le n^{1/4}$ for large $n$. Set
\[
 d=\floor{\frac{x}{16q^2\log x}}.
\]
Apply Lemma~\ref{lem:cover} exactly $q-2$ times, each time with
this $d$. Write $N_j=N_0^{d^j}$ for the order after $j$ steps.
Since $\log N_0=\Theta(x^2)$, at all stages
$\log N_j=O_q(x^q)$. For sufficiently large $n$ we therefore have
$\log(8q\log N_j)\le 2q\log x$. The logarithm of the total
multiplicative loss in the minor bound is at most
\[
 (q-2)d\,2q\log x\le x/8.
\]
The final cover has multiplicity one. Its colour classes have minor
number at most $n^{3/8}<\floor{n^{9/20}}$. Apply
Lemma~\ref{lem:typical} and the interval hull argument. Finally,
\[
 \log N_{q-2}=d^{q-2}\log N_0
 =\Theta_q\left(\frac{x^q}{(\log x)^{q-2}}\right).
\]
This includes $q=2$, when no reductions are needed.
\end{proof}

For completeness, the upper scale follows directly from a
multicolour form of the splitting argument. Let $U_1=n$ and
$U_q=n^{\ceil{\log_2 U_{q-1}}}$. For a fixed $n$-vertex matching,
any $q$-colouring on $n^j$ vertices gives a copy in colour one or
a set of $2^j$ vertices with no pair of colour one. This follows
from the induction with $b=1$ in Lemma~\ref{lem:upper} with all other
colours merged. Induction on $q$ now gives $\ro(M;q)\le U_q$,
and the recurrence yields $\log U_q=O_q((\log n)^q)$.

\clearpage
\section{Further questions}

For $q\ge3$ it remains to determine whether
$\log\max_M\ro(M;q)$ has order $(\log n)^q$. There is a specific
difficulty in repeating the tree construction in place of each
cover reduction. If the branching factor is raised from $t$ to
$N_0=t^L$ while the test size stays $t$, then the local count of
candidate sets rises from $t^{iw}$ to $t^{Liw}$. The tail
$t^{-2iw}$ used in \eqref{eq:group} no longer pays for that count.
A direct repetition would require a different sparsity estimate.

For two colours, one can ask whether
$\log R_{\le}(n,n/2+1)/(\log n)^2$ has a limit, and whether the
same constant describes a typical matching. Even for bounded
interval chromatic number the optimal numerical exponent remains
a finer problem than the uniform order in Theorem~\ref{thm:k}.

\end{document}